\PassOptionsToPackage{hyphens}{url}
\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage[paper=a4paper,textwidth=155mm,textheight=231mm,centering]{geometry}
\usepackage{microtype,xcolor}
\definecolor{inkblue}{RGB}{26,65,112}
\usepackage[unicode,colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={A Rigid Affine Cover of the Gestalt of Berkovich Motives}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbf Z}
\newcommand{\F}{\mathbf F}
\newcommand{\OO}{\mathcal O}
\newcommand{\mot}{\mathcal D}
\newcommand{\V}{\mathcal V}
\newcommand{\KK}{\mathcal K}
\newcommand{\MM}{\mathfrak M}
\newcommand{\TT}{\mathcal T}
\newcommand{\RR}{\mathscr R}
\newcommand{\LL}{\mathscr L}
\newcommand{\Sp}{\mathbb S}
\newcommand{\PP}{\mathbf P}
\newcommand{\AAff}{\mathbf A}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\one}{\mathbf 1}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Map}{Map}
\DeclareMathOperator{\Mod}{Mod}
\DeclareMathOperator{\Alg}{Alg}
\DeclareMathOperator{\Gest}{Gest}
\DeclareMathOperator{\Corr}{Corr}
\DeclareMathOperator{\Fun}{Fun}
\DeclareMathOperator{\PrL}{Pr^L}
\DeclareMathOperator{\RMod}{RMod}
\DeclareMathOperator{\LMod}{LMod}
\title[A rigid affine cover of the Gestalt of Berkovich motives]{A Rigid Affine Cover\\of the Gestalt of Berkovich Motives}
\author{}
\date{}
\begin{document}
\begin{abstract}
We construct a $0$-proper cover of the integral Gestalt of Berkovich
motives by a $1$-affine Gestalt that is $0$-proper over the
integral coefficient base. This proves Conjecture~13.3 of
Scholze and Stefanich. After adjoining a square root of $-1$
and trivializing $\Z(1)[2]$, we form an algebra of oriented
Brauer matchings on the projective line. Contracting a circle
by the reduced trace makes the identity of the free line object
a retract of a map through the unit. This gives a categorical
K\"unneth formula on the cover. In degree $n$ of the \v{C}ech
nerve the coefficients are families of motives on powers of
the line with $n+1$ commuting matching actions.
Every term of the nerve is $1$-affine and
$0$-proper, also after imposing characteristic $p$ or changing
coefficients to $\F_\ell$.
\end{abstract}
\maketitle
\noindent\textbf{AI use.} This paper was written by GPT-6.3 Astra through interactive prompting by Roelof van Dijk. All mathematical novelty should be attributed to the LLM.

\section{Introduction}

The diagonal of a projective line has two uses. Viewed as a
correspondence, it identifies the line with its dual and lets
one transpose an input to an output. Viewed as a divisor, its
class gives a map of kernels and has degree one in either
variable. Over the complex numbers these two calculations
can be seen in
\[
 H^*(\mathbf P^1\times\mathbf P^1,\Z)
       =\Z[h_x,h_y]/(h_x^2,h_y^2).
\]
The diagonal class $h_x+h_y$ has square of degree two, whereas
integration of its product with $u+vh_y$ over the $y$-line
gives $u+vh_x$. In particular the latter operator remains the
identity modulo two.

We use the second calculation to solve an affineness problem
in higher algebraic geometry. Let
\[
 D=\Gest(D(\Z)),\qquad
 \mathfrak M=[\mathcal M_{\mathrm{arc}}(\Z)]_{\mathrm{mot}}
\]
be the integral coefficient base and the Gestalt of Berkovich
motives in Lectures IX and XIII of
Scholze--Stefanich \cite{Gestalten}. The category
$\OO(\MM)_2$ has a generating family of objects $[X]$ indexed
by geometric charts. The enriched Hom from $[X]$ to
$[Z]$ consists of motives on $X\times Z$. At the tensor unit
this recovers $\OO(\MM)_1$, the motives on the base.
For a $1$-affine Gestalt the whole second level is recovered
from the first by taking module categories. Conjecture~13.3
of \cite{Gestalten} asks for a cover $Y\to\MM$ with $Y$
$1$-affine and $0$-proper over $D$.

\begin{theorem}[Integral rigid atlas]\label{thm:new-rigid-atlas}
There is a $0$-proper cover $Y\to\mathfrak M$ for which
\[
 Y_n=\underbrace{Y\times_{\mathfrak M}\cdots
                      \times_{\mathfrak M}Y}_{n+1}
 \qquad(n\geq0)
\]
is $1$-affine and $0$-proper over $D$. The same assertions hold
upon restriction to the closed characteristic-$p$ locus,
upon extension of coefficients to $\Gest(D(\F_\ell))$, and
upon both changes together, for every pair of primes $p,\ell$.
\end{theorem}

The equation $p\cdot 1=0$ is imposed in the universal normed
ring. The coefficient extension replaces $D$ by
$\Gest(D(\F_\ell))$. These operations are independent, and
$p=\ell$ is allowed. Throughout, absolute affineness refers
to the coefficient base.

The cover factors as
\[
 Y=\Gest_{\mathcal T}(\mathscr R)
   \longrightarrow
 \mathcal T=\Gest_{\mathcal T_0}(\mathscr L)
   \longrightarrow
 \mathcal T_0=[\mathcal M_{\mathrm{arc}}(\Z[i])]_{\mathrm{mot}}
   \longrightarrow \mathfrak M .
\]
The first extension removes the real points.
The Laurent algebra $\mathscr L$ trivializes the even Tate line.
Over this periodized base write $W$ for the projective-line
kernel object. Its evaluation and coevaluation are both an
object duality and an adjunction of arrows. The algebra
$\mathscr R$ is freely assembled from signed words of copies
of $W$ and $W^\vee$, with coherent matching operations.
Transposing strands in the bar resolution of multiplication
exhibits its right adjoint as a module map. This proves
relative properness.

The decisive relation is the adjunction triangle
\begin{equation}\label{eq:key-triangle}
 (\lambda e)\circ(e\eta)=1_e,
\end{equation}
where $e$ and $c$ are the diagonal evaluation and its right
adjoint and $\eta,\lambda$ are the unit and counit. In the matching algebra,
the identity of the cap and the unit of this adjunction give
two transformations whose composite is the same triangle.
On transposing by object duality they exhibit the identity
of $\mathscr R\otimes W$ as a retract of a composite through
the unit $\mathscr R$. Every chart embeds as a locally closed
subspace of a power of the line. Extension by zero followed
by restriction therefore gives a second retraction. Together
they give generation at level two by the unit.

Here is the effect on coefficients. For charts over
$B=\mathcal M_{\mathrm{arc}}(\Z[i])$ write $A_Y=\OO(Y)_1$
and let $\mot_Y(X)$ be the enriched Hom from the unit
to the pullback of $[X]$ on $Y$. Exterior product induces
\[
       \mot_Y(X)\otimes_{A_Y}\mot_Y(Z)
             \xrightarrow{\ \sim\ }\mot_Y(X\times_B Z).
\]
Theorem~\ref{prop:new-cover-coefficients} computes both sides
in terms of motives and matchings. In
Theorem~\ref{thm:nerve-coefficients} the same calculation
describes the entire cosimplicial coefficient category.

\section{The coefficient geometry and its diagonal}
\label{sec:geometry}

\subsection*{Coefficients and affine maps}

Write $\kappa=\aleph_1$ and
$\mathcal V=\mathrm{Pr}^L_\kappa=1\mathrm{Pr}$ for the
presentable categories with countably compact generators and
the cocontinuous functors preserving countably compact
objects. Compact means $\kappa$-compact throughout. All
categories and their colimits are understood in the
$\infty$-categorical sense.

A Gestalt $S$ is the formal opposite of a Stefanich ring,
a tower of presentably symmetric monoidal categories
$\OO(S)_r$ of level $r$ with
$\OO(S)_r\simeq\underline{\End}_{\OO(S)_{r+1}}(\one)$.
Here $1\mathrm{Pr}=\V$ and
$(r+1)\mathrm{Pr}=\Mod_{r\mathrm{Pr}}(\V)$
\cite[Definitions 1.15 and 3.13]{Gestalten}.
For $h:T\to S$ write $B_r(h)=(\OO(T)/\OO(S))_r$
for the relative algebra in $\OO(S)_{r+1}$. It is the
image of the unit under the right adjoint to extension
of scalars at level $r+1$, with its induced multiplication.
An $r$-affine map is the relative spectrum $\Gest_S(B)\to S$
of a commutative algebra $B$ at level $r+1$. Then
\[
 B_r(h)=B,\qquad
 \OO(T)_{r+1}=\Mod_B(\OO(S)_{r+1}).
\]
The higher relative algebras are obtained by iterating the
internal module construction. The spectrum functor is fully
faithful on opposite algebras. For an $r$-affine map its
algebra pulls back under base change, and fibre products
correspond to tensor products
\cite[Propositions 6.2, 6.6 and Definition 6.5]{Gestalten}.

The map $h$ is $n$-prim if for every $m\ge n+1$ the unit
$\one\to B_m(h)$ admits a right adjoint in $\OO(S)_{m+1}$.
It is $n$-proper if this holds for $h$ and all its iterated
diagonals. A closed immersion is a $0$-proper monomorphism,
hence $0$-affine. A cover is a map whose augmented
\v{C}ech nerve is a colimit diagram
\cite[Definitions 6.9, 6.12, 8.9, Proposition 8.7(ii) and
Section 7.4]{Gestalten}.

\subsection*{The geometric generators}

Let $B=\mathcal M_{\mathrm{arc}}(\Z)$ or
$\mathcal M_{\mathrm{arc}}(\Z[i])$. We use the charts
of \cite[Lecture XIII, p.~112]{Gestalten}, in the slice
over $B$. These are light arc-stacks admitting a locally
closed immersion into a finite-dimensional affine space.
An immersion over the integers gives one over $B$ by
taking the graph of the structure map, since $B$ is separated.
Write $\mathcal B$ for this category, $\mot(X)$ for integral
\'etale Berkovich motives, and $\KK_B$ for the second
coefficient category of $[B]_{\mathrm{mot}}$.
For charts $X,Y$ write $[X],[Y]$ for their objects in
$\KK_B$. The kernel formulas are
\begin{equation}\label{eq:kernels}
 \begin{split}
 \underline{\Hom}([X],[Y])&=\mathcal D(X\times_B Y),\\
 L\circ K&=(p_{13})_!(p_{12}^*K\otimes p_{23}^*L),\\
 1_{[X]}&=(\Delta_X)_!\one_X .
 \end{split}
\end{equation}
The three projections in the second formula are on the
triple product. We write $[A,B]_{\mathcal V}$ for an
enriched Hom and $\operatorname{hom}(A,B)$ for its
$\kappa$-compact part. Thus the latter is the category of
arrows in the countable presentation, and its morphisms
are transformations. Composition in this part preserves
countable colimits in each variable. A map of charts $u$
gives two graph kernels, denoted by $u_!$ and $u^*$.
The first has the direction of $u$ and the second has the
reverse direction. For a proper map $u_!=u_*$.

The kernel presentation
\cite[Lecture IX, pp. 78--82]{Gestalten},
\cite[Definition 2.5 and Corollary 2.7]{Aoki}
is the presentable category of modules for $\mathcal D$
in $\Fun(\Corr(\mathcal B),\mathcal V)$ with Day tensor.
Here $\Corr$ denotes spans, composed by fibre product.
The objects $[X]$ are free modules on representables.
In particular
\begin{equation}\label{eq:atomic}
                  [[X],M]_{\mathcal V}\simeq M(X).
\end{equation}
This functor preserves colimits and is $\mathcal V$-linear.
Such an object is called atomic. The free charts generate
under colimits and the $\mathcal V$-action by enriched
Yoneda and the free module resolution. The unit is $[B]$.

We use two geometric inputs from Lecture XIII.
The diagonal $\Delta_{\MM/D}$ is $1$-affine and
$0$-proper \cite[p.~115]{Gestalten}. After adjoining a
primitive root of unity of order $n>2$, the resulting
Gestalt is $0$-proper over $D$ by
\cite[Theorem 13.1]{Gestalten}. We use $n=4$.

\subsection*{The projective line in the kernel category}

Let $P=\PP^1_B$. The closed unit discs $D_0,D_\infty$ in
the coordinates $t,t^{-1}$ cover $P$ and meet in the
circle $C$ given by $|t|=1$. The line is proper and static
($0$-truncated). See \cite[proofs of Propositions 10.7 and
10.19]{Aoki} for the extended norm and
\cite[Proposition 9.3 and Corollary 10.2]{Berkovich} for
the relative operations. Write $i_0,i_\infty,k$ for the
three inclusions into $P$.

\begin{lemma}\label{lem:projective-gluing}
The pushout
\[
       W=[D_0]\amalg_{[C]}[D_\infty]
\]
along the closed pushforwards has the kernel formulas
\eqref{eq:kernels} for $[P]$. The same formulas hold for
products of charts with powers of $P$, using the tensor
powers of $W$.
\end{lemma}

\begin{proof}
Take the product of the closed cover with any chart $X$,
suppressing $X$ in the inclusions. Restriction gives
\[
 \mot(X\times_B P)\simeq
 \mot(X\times_B D_0)\times_{\mot(X\times_B C)}
 \mot(X\times_B D_\infty).
\]
Indeed a pair with common restriction $M_C$ glues by
\[
 \operatorname{fib}(i_{0*}M_0\oplus i_{\infty*}M_\infty
                    \longrightarrow k_*M_C).
\]
The arrow is the difference of the two restrictions.
Closed base change recovers the given coefficients on the
discs. Conversely the natural map to this fibre for a
coefficient on $X\times_B P$ is an equivalence on both
discs, hence everywhere by arc descent.

The same category is the pushout along the closed
pushforwards. Indeed, given cocontinuous functors $G_0,G_\infty$
out of the two disc categories into a presentable stable
category, with common restriction $G_C$ along the two
pushforwards from the circle, extend them by
\[
 M\longmapsto
 \operatorname{fib}\bigl(G_0 i_0^* M\oplus G_\infty i_\infty^* M
                  \longrightarrow G_C k^* M\bigr).
\]
The arrows come from the units of restriction and closed
pushforward. On $i_{0*}M_0$ the second summand maps
isomorphically to the last term by base change. The first
summand does so on $i_{\infty*}M_\infty$. The preceding
fibre formula forces this extension for every cocontinuous
functor, naturally also on transformations. This computes
the pushout in $\PrL$ since stable presentable categories
are closed under colimits there. The calculation applies
in $\V$ by \cite[Proposition 3.3 and Theorem 3.4]{Gestalten}.

Mapping out of $W$ now gives the restriction pullback.
Mapping into $W$ from $[X]$ gives the pushforward pushout
by \eqref{eq:atomic}. Tensor distributes over the defining
pushout, so iteration gives the Hom formula for all the
indicated products. On exterior variables convolution
restricts by base change. On an intermediate copy of $P$,
apply the first fibre formula to the integrand and push
forward. Exactness gives precisely the two disc convolutions
with their common circle term removed by the fibre.
Equivalently one can first decompose the incoming kernel
into the two closed extensions and their intersection and
then restrict the outgoing kernel to each piece. This
identifies composition and the diagonal identity. The
comparisons commute with further products and gluing since
all the restriction maps come from the same Cartesian squares.

In particular compactness can be checked on the pieces
and their intersections. Their restriction functors preserve
compact objects by \cite[Proposition 3.3]{Gestalten}. In the
other direction, mapping spaces in the pullback are finite
limits, which commute with $\kappa$-filtered colimits.
\end{proof}

\subsection*{Two dualities of the projective line}

Write $P^r$ for the power over $B$. Let $\pi:P\to B$
and $\Delta:P\to P^2$.
The arrows
\begin{equation}\label{eq:dual}
 e=\pi_*\Delta^*:W\otimes W\to\one,\qquad
 c=\Delta_*\pi^*: \one\to W\otimes W
\end{equation}
have the same kernel $\Delta_*\one_P$ with opposite choices
of source and target. On the products of discs it is the
closed extension of the unit from $x=y$ or $xy=1$, hence
compact. These arrows make $W$ self-dual. In
$(1_W\otimes e)(c\otimes1_W)$
the two diagonal equations on the three coordinates identify
all three with one exterior coordinate. Proper base change
in \eqref{eq:kernels} gives $\Delta_*\one_P$. The reverse
order gives the other identity.

Put $J=\Z(1)[2]$. There is also an adjunction between
arrows, with its Tate twist.

\begin{lemma}\label{lem:new-evaluation-adjunction}
The right adjoint of $e$ is
$c_J=\Delta_*(\pi^*(-)\otimes J)$. The counit $ec_J\to1_{\one}$
is the reduced trace $\pi_*J\to\one$. Upon trivialization
of $J$ these give $e\dashv c$ with unit
$\eta:1_{W\otimes W}\to ce$ and counit
$\lambda:ec\to 1_{\one}$.
\end{lemma}

\begin{proof}
The projective-line computation in
\cite[Proposition 9.3]{Berkovich} gives
$\pi_\sharp(-)=\pi_*(-)\otimes J$, left adjoint to
$\pi^*$. Hence $\pi_*$ has right adjoint
$\pi^*(-)\otimes J$. To construct the transformations
inside the kernel category, observe that $c_J e$ on
$P^2\times P^2$ has kernel
$(\Delta\times\Delta)_*J$. Pulling the identity kernel
back along $\Delta\times\Delta$ gives the diagonal
kernel on $P\times P$. Consequently the divisor class
of $\OO(\Delta)$, with its trivialization away from the
diagonal, gives the transformation
$1_{W\otimes W}\to c_J e$. The other composite has
kernel $\pi_*J$, since $\Delta^*\Delta_*\simeq1$.
Use its reduced trace, with the normalization in
\cite[proof of Proposition 9.3]{Berkovich}.

Here is the contraction on the kernel itself. Write
$h=c_1(\OO_P(1))\colon\one_P\to J$ and use the same
letter for its adjoint on $B$. The point at infinity splits
off the constants, giving
\[
       \pi_*J\simeq J\oplus\one,\qquad
       \tr_{\mathrm{red}}(h)=1.
\]
Indeed, the two affine charts identify the reduced motive
of $(P,\infty)$ with the suspension of the reduced motive
of $(\mathbf G_m,1)$, hence with $J$
\cite[Definition 5.18 and proof of Proposition 9.3]{Berkovich}.
In the frames $X_0,X_1$ of $\OO(1)$, the class $h$ is the
boundary of $t=X_1/X_0$ on the overlap. This coordinate
represents the identity on the reduced motive of $\mathbf G_m$,
so its suspension has reduced trace one. On a complex
geometric fibre the transition $e^{i\theta}\mapsto e^{i\theta}$
on the equator has winding number $+1$, giving
$\int_{\PP^1(\mathbf C)}c_1(\OO(1))=1$.

The kernel of $e c_J e$ is $\Delta_*\pi^*(\pi_*J)$.
The inserted class on the exterior diagonal coordinate $x$
and the intermediate coordinate $y$ is $h_x+h_y$ since
$\OO(\Delta)=\OO(1,1)$. The two triangles reduce respectively to
\[
 \tr_{\mathrm{red},y}(h_x+h_y)=0+1,\qquad
 \tr_{\mathrm{red},x}(h_x+h_y)=1+0.
\]
The second calculation retains the exterior tensor factor
$J$ of $c_J$. Both use the projection formula and commute
with pullback.

For the coherent adjunction, retain the counit
$\lambda_J:ec_J\to1_{\one}$. For any arrows $A:V\to W\otimes W$
and $Q:V\to\one$, the map $\phi\mapsto(\lambda_J Q)(e\phi)$ gives
\[
\Map(A,c_J Q)\longrightarrow\Map(eA,Q).
\]
The proposed unit supplies a map backwards. Both composites
are invertible by the preceding contractions. This gives
the natural adjunction equivalence, and its inverse image
of the identity of $e$ is the coherent unit. The triangle
identities follow from this adjunction. Periodizing $J$
identifies $c_J$ with the arrow in \eqref{eq:dual}.
\end{proof}

\section{The two scalar extensions}
\label{sec:periodize}

\subsection*{The cyclotomic cover}

At a real point the group $C_2=\langle\sigma\rangle$
explains the integral obstruction to commuting pushforward
with sums. For trivial actions the comparison in degree zero is
\[
 \bigoplus_{j\ge0} H^0 R\Gamma(C_2,\F_2[j])
   \longrightarrow H^0 R\Gamma\Bigl(C_2,\bigoplus_{j\ge0}\F_2[j]\Bigr),
 \qquad
 \bigoplus_{j\ge0}\F_2\hookrightarrow\prod_{j\ge0}\F_2 .
\]
Indeed applying Hom to the periodic resolution with differential
$1+\sigma$ gives zero differentials and a product in total
degree zero. Adjoining $i$ removes these points.

\begin{lemma}\label{lem:cyclotomic-chart}
The map
$\mathcal T_0=[\mathcal M_{\mathrm{arc}}(\Z[i])]_{\mathrm{mot}}
\to\mathfrak M$ is a relatively $1$-affine, $0$-proper cover. Its source is
absolutely $2$-affine and $0$-proper over $D$.
\end{lemma}

\begin{proof}
Write $S=\mathcal M_{\mathrm{arc}}(\Z)$,
$T=\mathcal M_{\mathrm{arc}}(\Z[i])$ and $T_n=T^{n+1}_S$.
The bounded equation $t^2+1=0$ with $|t|\le1$ presents $T$
after uniform completion. Both rings are topologically of
finite presentation \cite[Definition 9.49]{Aoki}. Every
Banach field over $\Z$ has a complete extension containing
such a root, necessarily of norm one. In characteristic two
one may take the root $1$. Thus $T\to S$ is an arc cover
by \cite[Definition 3.1]{Berkovich}.

Apply \cite[Theorem 13.1 with $n=4$]{Gestalten} for
absolute $0$-properness. The graph of $f:\TT_0\to\MM$ in
$\TT_0\times_D\MM$ is a base change of the diagonal of
$\MM$. The second projection is a base change of
$\TT_0\to D$. Both are $0$-proper, hence so is $f$.
The equation $t_1=t_2$ cuts out the closed diagonal of
$T/S$. Transmutation carries it to the closed immersion
$\Delta_f$ by \cite[Proposition 9.5 and Remark 9.6]{Gestalten}.
Thus $\Delta_f$ is $0$-affine, so $f$ is $1$-affine by
\cite[Proposition 8.1(2)]{Gestalten}.

The diagonal over $D$ is the composite of $\Delta_f$ with
$\TT_0\times_{\MM}\TT_0\to\TT_0\times_D\TT_0$, a base
change of $\Delta_{\MM/D}$. Hence it is $1$-affine by
\cite[Proposition 6.6]{Gestalten}. Since $\TT_0\to D$ is
$0$-proper and thus $2$-prim, Proposition~8.1(2) with $n=1$
gives absolute $2$-affineness of $\TT_0$.

We prove descent using proper pushforwards. For coefficients
$\Lambda=\Sp$ (the sphere) or $\Z$, denote the corresponding
motives by $\mot_\Lambda$. We claim that the augmentation
\begin{equation}\label{eq:proper-descent}
   \left|[n]\longmapsto\mot_\Lambda(T_n)\right|_*
                  \longrightarrow \mot_\Lambda(S)
\end{equation}
is an equivalence of presentable categories. The subscript
means that the simplicial operators are pushforwards.

For the sphere use the kernel category on topologically
finitely presented uniform Banach rings of
\cite[Definition 10.6]{Aoki}. Every $T_n$ belongs to this
site, which is closed under finite fibre products.
By \cite[Corollary 10.25 and Theorem D]{Aoki} the algebra
$[T]$ satisfies descent there. Its underlying object is self-dual by
the diagonal correspondence. Thus \cite[Proposition 5.3(iii)
and Definition 5.1]{Aoki} identifies the realization of
$([T]^\vee)^{\otimes(\bullet+1)}$ with the unit. Under
diagonal duality the transpose of a graph is the reversed
graph. In particular the dual of pullback along a projection
or diagonal is the corresponding proper pushforward.
Apply the colimit-preserving enriched Hom from the terminal
chart, as in \eqref{eq:atomic}. Its values are precisely
$\mot_{\Sp}(T_n)$ and $\mot_{\Sp}(S)$. Here one can use
any sufficiently large regular cardinal for the spherical
presentation \cite[Corollary 2.7]{Aoki}, since passage to
$\PrL$ preserves the colimit \cite[Theorem 3.4]{Gestalten}.
This proves
\eqref{eq:proper-descent} for $\Sp$.

To pass to $\Z$ apply the colimit-preserving operation
$-\otimes_{\mathrm{Sp}}D(\Z)$ on stable presentable
categories. For any of these spaces $X$ we have
\[
   \mot_{\Sp}(X)\otimes_{\mathrm{Sp}}D(\Z)
       \simeq \Mod_{H\Z_X}(\mot_{\Sp}(X))\simeq\mot_{\Z}(X),
\]
where $H\Z_X$ is the constant integral ring spectrum in
motives. Indeed modules in finitary sheaves of spectra are
finitary sheaves of $H\Z$-modules, since the finite-product
and filtered-colimit tests are made on underlying spectra
\cite[Proposition 4.12]{Berkovich}. Disc invariance is
tested in the same way. On a disc-local target the action maps
and their coherences factor through disc localization of the
source by the monoidal localization property.
Passing to the stabilization commutes
with scalar extension by its universal property, since the
reduced projective line maps to $\Z(1)[2]$
\cite[Definition 10.2]{Aoki}, \cite[Definition 9.1 and
Proposition 9.3]{Berkovich}. Pullbacks respect this
description. For each transition $q$ the projection formula
\cite[Theorem 10.3 and Corollary 10.5]{Aoki}
identifies $q_*(H\Z\otimes M)$ with $H\Z\otimes q_*M$.
Thus scalar extension also gives the integral pushforwards,
first on free modules and then by the free resolution.
This proves \eqref{eq:proper-descent} integrally. All integral
transitions are in $\V$ by the six-functor formalism of
\cite[p.~112]{Gestalten}, and its Theorem~3.4 computes their
colimit in $\PrL$.

Finally $0$-properness gives $1$-suaveness by
\cite[Proposition 6.21]{Gestalten}. For such a map the
criterion of \cite[Proposition 8.11(i)]{Gestalten} asks that
the unit be a retract of an object in the image of the
augmented pushforward colimit at level one. Transmutation
preserves fibre products and identifies that diagram with
\eqref{eq:proper-descent} for $\Z$
\cite[Proposition 9.5 and proof of Proposition 9.7]{Gestalten}.
The augmentation is an equivalence, so the criterion applies.
\end{proof}

\subsection*{The Tate line}

We also use the following consequence of
\cite[Proposition 6.21 and Corollary 8.15]{Gestalten}.
A $0$-proper map over a base with stable level-one
coefficients is a cover if its coefficient unit
$\one\to f_*\one$ splits. Indeed $0$-properness
gives $1$-suaveness, and the splitting places the unit
in the thick tensor ideal of $f_*\one$, giving the
descendability condition. All of our coefficient systems
are stable by their $D(\Z)$-linearity.

\begin{lemma}[Tate periodization]\label{lem:new-tate-periodization}
On $\mathcal T_0$, the Laurent sum
\[
                 \mathscr L=\bigoplus_{j\in\Z}J^{\otimes j}
\]
has a commutative algebra structure with invertible graded
products. Its relative spectrum $\mathcal T\to\mathcal T_0$
is a $0$-affine, $0$-proper cover carrying a trivialization
of $J$.
\end{lemma}

\begin{proof}
By cancellation and the discussion following
\cite[Lemma 7.3]{Berkovich}, the endomorphism space of
each tensor power is discrete and the permutation actions
on the Tate powers are coherently trivial. The shift by
two has positive symmetry. Thus the rule $j\mapsto J^j$
defines a symmetric monoidal functor from the discrete
monoid $\mathbf N$ to the Picard groupoid of the coefficients.
Indeed all permutations of the factors act by the identity
and the associativity maps are the tensor coherences.
Group completion extends this functor to $\Z$, using dual
powers in negative grades. Summing the graded products
gives the algebra.

Each $J^j$ is $\kappa$-compact by invertibility and
compactness of the unit in the conventions of
\cite[Fact 1.14 and Definitions 1.15, 3.13]{Gestalten}.
Every finite tensor power of $\mathscr L$ is a countable
sum of such powers. An algebra map is specified by the
maps on the tensor powers and the coherences over finite
pointed sets. A skeleton of their category has countably
many simplices. Limits of this size commute with
$\aleph_1$-filtered colimits of spaces. Such colimits of
algebras are computed on the underlying objects because
the diagonal of a filtered index category is cofinal in
its finite products. Thus $\LL$ is compact as a commutative
algebra. The right adjoint of the relative spectrum
construction on the ring side preserves $\kappa$-filtered
colimits by \cite[Proposition 6.2 and Section 6.2]{Gestalten}.
Hence the corresponding Stefanich algebra is countably presented.

The relative affine map is $0$-proper by
\cite[Proposition 6.13(i)]{Gestalten}. On coefficients the
adjunction is free module and restriction of scalars.
The pushed unit is $\mathscr L$, and projection onto
grade zero splits its unit. Apply the split-unit criterion.
Multiplication $J\otimes\mathscr L\to\mathscr L$
is the invertible grade translation.
\end{proof}

\subsection*{Periodized kernels}

Fix $B=\mathcal M_{\mathrm{arc}}(\Z[i])$, so
$\KK_B=\OO(\TT_0)_2$. Write $\mathcal C=\OO(\TT)_2$
and $A_{\LL}=B_1(\TT\to\TT_0)\in\KK_B$. The two levels of the
scalar extension are related by
\begin{equation}\label{eq:periodized-kernels}
 \mathcal C=\Mod_{A_{\LL}}(\KK_B),\qquad
 [A_{\LL}\otimes[X],A_{\LL}\otimes[Z]]_{\V}
     \simeq\Mod_{\LL}(\mot(X\times_B Z)).
\end{equation}
Here $\LL$ acts through pullback from $B$. To see the
second formula, recall from \cite[proof of Proposition 6.2]{Gestalten}
that $A_{\LL}$ is the image of the category of $\LL$-modules
under $\Mod_{\mot(B)}(\V)\to\KK_B$. The free and forgetful
arrows $u:\one\rightleftarrows A_{\LL}:v$ satisfy
\[
        vu=\LL,\qquad |u\LL^\bullet v|\simeq 1_{A_{\LL}}.
\]
The second identity is the free module resolution, preserved
by the enriched functor since the bar is countable and its
terms are compact arrows. Tensoring these identities by $[Z]$
and mapping from $[X]$ gives the module comparison. Explicitly
a module $M$ in $\mot(X\times_B Z)$ goes to the bar
$|(u\otimes1_{[Z]})\LL^\bullet M|$, whose restriction by
$v\otimes1_{[Z]}$ is split over $M$. The other composite is
the identity by the displayed resolution. Free extension
in the source gives \eqref{eq:periodized-kernels}.
This argument also applies to the products of
Lemma~\ref{lem:projective-gluing}. Write $\mot_{\TT}$ for
these module categories. Composition uses
\eqref{eq:kernels} with tensor over the pulled-back $\LL$.
This follows on free kernels from monoidality of free
extension and on arbitrary kernels by the two module bars.

From now on we denote free images by the same symbols.
In particular $W,e,c$ satisfy
\begin{equation}\label{eq:two-triangles}
 (1_W\otimes e)(c\otimes1_W)=1_W,\qquad
 (\lambda e)(e\eta)=1_e .
\end{equation}
The first identity transposes arrows. The second splits a
pair of transformations between arrows.

\section{The algebra of oriented matchings}
\label{sec:matching}

We seek a commutative algebra receiving maps from $W$ and
$W^\vee$. Their product has domain $W\otimes W^\vee$,
the domain of evaluation. To compare the two maps we
include a cap from the word $+-$ to the empty word and
a cup in the reverse direction. Closing these operations
under tensor and composition leads to oriented matchings.

\begin{definition}
A word is a finite ordered list of $+$ and $-$. Its dual
reverses the order and negates the signs. Write $a b$ for
concatenation and $0$ for the empty word. In $\mathcal C$ set
$W_a$ equal to the corresponding tensor word in $W,W^\vee$,
and $W_0=\one$. A matching $s:a\to b$ is a partition of
the positions of $a^\vee b$ into pairs of opposite signs.
Each pair is called a strand. A through strand preserves
the sign on the input and output words. A cup or a cap
joins opposite signs on one side.
\end{definition}

If $E(s)$ is the set of strands, let
\[
 P^{|a|}\xleftarrow{p_s} P^{E(s)}
                  \xrightarrow{q_s}P^{|b|}
\]
assign the strand coordinate to each of its two ports.
The corresponding arrow is $H_s=(q_s)_!p_s^*$,
and we put
\begin{equation}\label{eq:matrix}
 H_{a,b}=\bigoplus_{s:a\to b}H_s,\qquad
 L=\bigoplus_{a}W_a.
\end{equation}
All the individual arrows have compact kernels. Indeed
$(p_s,q_s)$ is closed in the product of projective powers
and $H_s$ is its pushforward of the unit. On a choice of
bounded disc for each port the strand conditions are
$x=y$ or $xy=1$ according to the chart coordinates.
The six-functor formalism with values in $\V$
\cite[Lecture XIII, p. 112]{Gestalten} gives compactness
on these charts and their intersections. Apply
Lemma~\ref{lem:projective-gluing} and then free extension
of coefficients, which preserves compactness by module
adjunction.

There are countably many words and finitely many
matchings between two words. Composition on enriched
Homs preserves colimits. The compact arrows there
admit countable colimits. The maps $i_a:W_a\to L$ and
$p_a:L\to W_a$ are the inclusions and projections.
Indeed restricting the enriched Hom out of $L$ to the
$W_a$ gives the product of Homs. A tuple of compact
arrows in this product is compact since the product
is countable. The projections are thus valid compact
arrows, with $p_a i_a=1$, $p_bi_a$ initial for $b\ne a$.
Restriction to the summands gives
$\bigoplus_a i_ap_a=1_L$. For every source $Q$ the functors
\[
    K\longmapsto(p_aK)_a,\qquad
    (K_a)_a\longmapsto\bigoplus_a i_aK_a
\]
are therefore inverse on arrows and transformations. In
particular $i_a\dashv p_a$, with identity unit and counit
the summand inclusion $i_ap_a\to1_L$.
These formulas express the matrix as one compact arrow
\[
                        H=\bigoplus_{a,b}i_bH_{a,b}p_a:L\to L .
\]

\begin{lemma}[Stacking]\label{lem:stacking}
The arrow $H$ is a coherent monad whose unit consists
of identity through matchings. Multiplication stacks
matchings and contracts each closed component by
$\lambda:ec\to1$. Disjoint union of matchings respects
these operations.
\end{lemma}

\begin{proof}
Join a composable string of labelled matchings along
their common ports to form a graph. The fibre product
of their strand-coordinate spaces assigns one coordinate
to each connected component. Equality along the edges
is precisely the condition of a constant coordinate on
that component. This identification is natural even
on the equality diagrams governing base change, since
$P$ is static. The components with exterior ports give
one exterior matching $s$. If $D'$ is the finite set of
closed components, the composite kernel is
\[
                         H_s\otimes\bigotimes_{d\in D'}ec .
\]
Here proper base change computes the fibre products and
the projection formula moves the independent closed
variables into separate tensor factors. Contract with
$\bigotimes_{d\in D'}\lambda$.

For a subdivision into consecutive intervals, first
perform the same identification for each interval.
Components closed in one interval are closed in the
whole graph. The rest contract to the strands of the
shorter string of interval matchings. Its closed
components are exactly the remaining closed components
of the original graph. Thus the product of the
contractions for the intervals and their composite is
tensoring the same finite family of counits, indexed by
a partition of $D'$. Further subdivisions refine that
partition. The coordinate identifications are maps of
limit cones for the same finite equality diagrams. The
base-change equivalences are their pasted mates.
The symmetric tensor operation on finite indexed
families is compatible with every refinement.
These maps therefore give the monad coherences for all
chains of subdivisions, or equivalently all monotone
maps of the indexing linear orders, including empty
fibres where insertion is the identity matching.
A rotation of a closed polygon fixes the constant
coordinate on its connected component. The
identification with one copy of $P$ is equivariant
under the whole rotation action, so applying its
counit respects that symmetry as well. Juxtaposition
takes disjoint union of the graphs and indexes their
closed components by the disjoint union. This proves
compatibility with the tensor operation.
\end{proof}

We realize $H$ by a colimit. Tensoring the colimit with
itself will give the two independent actions needed for
multiplication.

\begin{lemma}[The matching algebra]\label{lem:new-matching-monad}
There exists $\mathscr R\in\mathcal C$ with an internal
adjunction $I:L\rightleftarrows\mathscr R:R$ such that
$RI=H$. In the compact arrow categories there are
natural equivalences
\begin{align}
 \operatorname{hom}(\mathscr R,B)&\simeq
     \RMod_H(\operatorname{hom}(L,B)),\label{eq:outgoing}\\
 \operatorname{hom}(B,\mathscr R)&\simeq
     \LMod_H(\operatorname{hom}(B,L)).\label{eq:incoming}
\end{align}
They extend to the enriched presentable Homs.
Writing $I_a=Ii_a$ and $R_b=p_bR$ gives
$I_a\dashv R_a$ and $R_b I_a=H_{a,b}$.
Juxtaposition induces a commutative algebra structure
on $\mathscr R$ with unit $I_0$ and multiplication
\begin{equation}\label{eq:product}
                    m(I_a\otimes I_b)=I_{ab}.
\end{equation}
\end{lemma}

\begin{proof}
For a small category $K$ let $\mathcal P(K)$ be its
presheaves of spaces. Freeness gives
\[
 \Map_{\mathcal V}(\mathcal P(K),U)\simeq
             \Fun(K,U^\kappa)^\simeq,\qquad
 \mathcal P(K)\otimes\mathcal P(K')
       \simeq\mathcal P(K\times K').
\]
The compactness condition for extension is that the
representables have compact images. These are the
presentable tensor formulas of
\cite[Theorem 2.9 and Definition/Proposition 3.6]{Gestalten}.

Let $\mathcal M$ denote finite linear orders, including
the empty order, with monotone maps and ordinal sum.
It acts by $H^n$ on an order of length $n$. A map of
orders multiplies along its fibres and inserts the
monad unit on empty fibres. Lemma~\ref{lem:stacking}
gives all its associativity data. Let $\mathcal W$
be nonempty finite linear orders with maps preserving
their first element. It is a right $\mathcal M$-module
by appending an order. Extend these structures to the
free presentable categories. In $\mathcal C$ form the
weighted tensor product
\begin{equation}\label{eq:weighted-bar}
 \mathscr R=\mathcal P(\mathcal W)
          \otimes_{\mathcal P(\mathcal M)}L
     =\left|[n]\longmapsto
          \mathcal P(\mathcal W\times\mathcal M^n)\otimes L
       \right|.
\end{equation}
The faces are the two actions and concatenation and
the degeneracies insert the empty order.

Mapping \eqref{eq:weighted-bar} into $B$ gives an
equivariant functor from $\mathcal W$ into
$\operatorname{hom}(L,B)$. Its value $K$ on the
marked singleton determines its value $KH^n$ on the
marked order with $n$ further elements. Collapsing the
first two elements gives $KH\to K$. Conversely a
right $H$-action defines a functor on the marked
orders. Use the action on the first fibre and the
monad multiplication on every other fibre.
Composition partitions the ordered fibres, and the
coherent action identities for their subdivisions
give the equivariance. These prescriptions are
inverse. Replacing the mapping space by diagrams of
arrows indexed by $[i]$, equivalently tensoring the
bar by $\mathcal P([i])$, proves the same statement
on transformations and all their simplices.
This proves \eqref{eq:outgoing}.

The identity of $\mathscr R$ corresponds to $I$, and
the regular right action on $H$ corresponds to $R$.
Thus $RI=H$. Use the unit $\nu:1_L\to RI$ of the
monad and the counit $IR\to1_{\mathscr R}$ corresponding
to the action $IH\to I$. The triangles follow from the
unit identities of that action and the regular action
on $H$. In particular the triangle on $R$ restricts
under \eqref{eq:outgoing} to the composite
$H\xrightarrow{\nu H}HH\xrightarrow{\mu}H$.
The component adjunctions follow from $i_a\dashv p_a$.

The augmented bar of the identity
\begin{equation}\label{eq:identity-bar}
                      |I H^\bullet R|\longrightarrow 1_{\mathscr R}
\end{equation}
is an equivalence. After restriction by $I$ it is the
regular action bar split by insertion of the free unit,
and \eqref{eq:outgoing} detects equivalences.
For a left action on $Q:B\to L$, form $|I H^\bullet Q|$.
Postcomposing by $R$ gives the free resolution
$|H^{\bullet+1}Q|\to Q$, split on underlying arrows.
In the reverse direction \eqref{eq:identity-bar}
recovers the original arrow. Thus we obtain the
inverse to \eqref{eq:incoming}, naturally in $B$.
All the sums and bars in this construction are
countable on compact arrows. On enriched Homs the
split resolutions give the same comparison, without
a restriction on the arrow. For instance the inverse
of restriction from an enriched right module $K$
is the bar $|KH^\bullet R|$.
The two inverses follow from the regular resolution
and \eqref{eq:identity-bar} as above.

Tensoring \eqref{eq:weighted-bar} by any object $Q$
gives the same construction for $1_Q\otimes H$ since
tensor preserves colimits. Applying the outgoing
equivalence twice thus classifies arrows from
$\RR\otimes\RR$ by two commuting right actions.
For multiplication prescribe $I_{ab}$ on the free pair
$(a,b)$. The maps
$H_{a,a'}\otimes H_{b,b'}\to H_{ab,a'b'}$ from
juxtaposition give its two commuting right actions.
Lemma~\ref{lem:stacking} identifies the two orders
of applying the actions. Thus the two-variable bar
gives \eqref{eq:product}. For any finite family of blocks
choose an order and juxtapose in that order. Changing
the order gives a through matching identifying the two
concatenations. It intertwines the actions since moving
blocks past the juxtaposed matchings gives the same
labelled strands. For a string of regroupings the total
permutation sends each port to its final position,
independently of the intermediate orders. The through
matchings compose without circles. These comparisons
define the operations for finite families, compatible
with substitution and with the empty family. The
multi-variable outgoing equivalence transports them
and their coherences to $\RR$.
\end{proof}

In particular the four entries needed for the
construction are
\begin{equation}\label{eq:four}
 R_0 I_0=1_{\one},\qquad R_0 I_{+-}=e,\qquad
 R_{+-}I_0=c,\qquad R_{+-}I_{+-}=1_{W\otimes W^\vee}\oplus ce.
\end{equation}
The product of two copies of the cap-cup matching
in the last entry contracts the middle circle by
$\lambda$.

\section{Rigidity of the relative algebra}
\label{sec:rigidity}

For a countably presented $1$-affine map,
\cite[Proposition 6.14]{Gestalten} characterizes
$0$-properness by rigidity of its defining algebra. The
unit must admit a right adjoint, and multiplication must
admit a right adjoint linear over both factors. The empty
word gives the first adjoint. For the second we restrict
the actions along concatenation.

\begin{lemma}\label{lem:block-restriction}
The multiplication $m:\mathscr R\otimes\mathscr R\to
\mathscr R$ has right adjoint $m^R$, characterized
by
\[
                  (R_b\otimes R_c)m^R=R_{bc}.
\]
The two actions on these entries are induced by
juxtaposition into the concatenated word.
\end{lemma}

\begin{proof}
Apply \eqref{eq:incoming} in the two factors, using
that tensor commutes with the weighted bar. An arrow
into $\mathscr R\otimes\mathscr R$ is a matrix of
entries indexed by $(b,c)$ with commuting left actions
in the two factors. To an arrow $V:B\to\mathscr R$
associate the entries $R_{bc}V$, restricting the
action along
$H_{b,b'}\otimes H_{c,c'}\to H_{bc,b'c'}$.
Use the double bar to realize the matrix.
At $V=1_{\mathscr R}$ this defines $m^R$ and is
natural under precomposition.

For a free entry $(I_b\otimes I_c)A$ with
$A:B\to W_b\otimes W_c$, the required equivalence is
\[
 \Map(m(I_b\otimes I_c)A,V)
   \simeq\Map(A,R_{bc}V)
   \simeq\Map((I_b\otimes I_c)A,m^R V).
\]
It respects the action maps by construction. Resolve
an arbitrary arrow from $B$ by the two copies of
\eqref{eq:identity-bar}. The mapping spaces are the
limits of these free-entry mapping spaces, since
$m$ preserves the bar colimits. This gives the
adjunction with its natural unit and counit.
\end{proof}

Let $A=\mathscr R\otimes\mathscr R$. Its regular
module and the module $\mathscr R$ via $m$ have
the natural projection mate
\begin{equation}\label{eq:mate}
                     v\cdot m^R z\longrightarrow m^R(v\cdot z).
\end{equation}
Here $v,z$ are arrows with variable sources and their
source tensor is understood. The map is the mate of
$m(v\cdot m^R z)=v\cdot mm^R z\to v\cdot z$
using the counit.

\begin{lemma}[The projection mate]\label{lem:projection-bend}
The map \eqref{eq:mate} is an equivalence. Hence
$m\dashv m^R$ is an adjunction in $A$-modules.
\end{lemma}

\begin{proof}
Take $v=I_a\otimes I_0$ and $z=I_d$. Resolve the
first block of $m^R I_d$ by its free bar. Reading
the $(b,c)$ entry of \eqref{eq:mate} gives
\begin{equation}\label{eq:projection}
 \int^x(H_{ax,b}\otimes1_{W_c})(1_{W_a}\otimes H_{d,xc})
                         \longrightarrow H_{ad,bc}.
\end{equation}
The integral stands for the geometric realization
of the two-sided bar. In degree $k$ it sums over
$x_0,\ldots,x_k$ and takes the composites
\[
 W_{ad}\longrightarrow W_{ax_0c}
       \longrightarrow W_{ax_1c}\longrightarrow\cdots
       \longrightarrow W_{ax_kc}\longrightarrow W_{bc}
\]
given in order by $1_{W_a}\otimes H_{d,x_0c}$,
the $1_{W_a}\otimes H_{x_i,x_{i+1}}\otimes1_{W_c}$,
and $H_{ax_k,b}\otimes1_{W_c}$. Its augmentation
in degree zero is the composite
\[
 (H_{ax,b}\otimes1_{W_c})(1_{W_a}\otimes H_{d,xc})
    \longrightarrow H_{axc,bc} H_{ad,axc}
    \longrightarrow H_{ad,bc}.
\]
Indeed the counit of the block adjunction evaluates the
restricted action. Taking its mate first juxtaposes the
two identity blocks and then composes. In higher degrees
the intermediate matchings act by the same stacking
rule. Closed components use $\lambda$.

Transpose the $a$-input block in each degree by
the object duality in \eqref{eq:dual}. This moves
it to the left of the $b$-output, in reversed order
and with the signs changed. At the kernel level the
coevaluation repeats the coordinate on its old input
and its new output, so the through equalities eliminate
the old inputs. This gives the correspondence
$H_{x,a^\vee b}$ from $H_{ax,b}$ with the same
strand coordinates. Closing a string at the
$x$-ports has the same closed components after the
move. Thus it identifies all the bar faces and
degeneracies, including their counits. After
transposition \eqref{eq:projection} becomes
\[
              \int^x (H_{x,a^\vee b}\otimes1_{W_c})H_{d,xc}
                    \longrightarrow H_{d,a^\vee bc}.
\]
Put $y=a^\vee b$. This is the representable
right action $H_{-,y}$ applied to the left
action $H_{d,-c}$. To split the augmented bar,
append $y$ at the final position, move the final
matching to an interior arrow and put the
identity matching at the new end. In augmented
degree insert that identity directly. The last
face cancels the insertion and all earlier
faces commute with it. Consequently the augmentation
is an equivalence. Transpose back to obtain
\eqref{eq:projection}.

Interchanging the blocks proves the formula for
$I_0\otimes I_{a'}$. The two comparisons
compose to the mate for $I_a\otimes I_{a'}$ by
pasting adjunctions. Resolve $v$ and $z$ by their free
bars. Since the maps on
the resolved entries are the same mates and
colimits are preserved, this proves invertibility
for arbitrary entries. The unit and counit are
module transformations by the mate construction.
The underlying adjunction identities therefore
hold in modules.
\end{proof}

\begin{proposition}\label{prop:new-relative-rigidity}
The commutative algebra $\mathscr R$ is countably
presented and rigid. The map
$Y=\Gest_{\mathcal T}(\mathscr R)\to\mathcal T$
is a relatively $1$-affine, $0$-proper cover.
\end{proposition}

\begin{proof}
We check sizes and adjoints in the required
countable presentation. Forgetting a module
creates colimits on underlying objects. The tensor
of that colimit by each finite power of the
algebra gives its action. The mapping space of
modules is the limit over the action operations,
which verifies the universal property of the
colimit by interchanging limits. The same argument
for $H$-actions uses composition by $H^j$.
The enriched forgetful functors are
$\mathcal V$-linear.

The incoming equivalence \eqref{eq:incoming}
preserves and reflects compact arrows. The
underlying arrow is obtained by composition with
$R$, which preserves compact arrows by enriched
composition. Conversely the free resolution of
an action with compact underlying arrow has
countably many terms $IH^jQ$, each compact, so
its realization is compact. Free scalar extension
preserves compactness by the colimit-preserving
forgetful functor. It preserves atomic objects
by the enriched adjunction. In particular the
unit on $\mathcal T$ is atomic, using restriction
from the periodized coefficients and evaluation
at the terminal chart in \eqref{eq:atomic}.
Each word is dualizable, and the identity
\[
                    [W_a,M]_{\mathcal V}
          = [\one,W_{a^\vee}\otimes M]_{\mathcal V}
\]
shows that it too is atomic. The compactness of
the unit of $\mathcal V$ gives compactness of
these words.

Every weight of \eqref{eq:weighted-bar} is a
free presentable category on a countable
simplicial indexing category. It is
$\kappa$-compact in $\mathcal V$. Indeed, in the compact presentation of
\cite[Theorem 2.9]{Gestalten}, a diagram of
countably many simplices in a $\kappa$-filtered
colimit of categories, with any simplex of its
space of choices, lifts to a common stage.
Tensoring such a weight with an atomic
compact word is compact by enriched adjunction.
Expanding the coproduct $L$ and the bar gives
a countable colimit of these objects, hence
$\mathscr R$ is compact. For a finite tensor power
expand one bar per factor. The product of finitely
many countable diagrams is
countable, their words concatenate, and their
weights use the free presentable tensor product.
The finite-pointed-set argument of
Lemma~\ref{lem:new-tate-periodization} gives
countable presentation as an algebra. The relative
affine construction preserves the indicated
bound.

For rigidity use \cite[Proposition 6.14]{Gestalten}.
The unit has right adjoint $R_0$ by
Lemma~\ref{lem:new-matching-monad}, and
Lemmas~\ref{lem:block-restriction} and
\ref{lem:projection-bend} give the right adjoint
of multiplication internal to the two-sided
module category. This gives $0$-properness.
Finally its pushed unit is $R_0 I_0$.
The unit map is the unique empty matching
in \eqref{eq:four}, an equivalence.
The split-unit criterion of Section~\ref{sec:periodize}
gives the cover.
\end{proof}

\section{The integral retraction and absolute affineness}
\label{sec:atlas}

The relative construction reduces absolute affineness to
one generation problem. Let
\[
 \mathcal E=\OO(Y)_2=\Mod_{\mathscr R}(\mathcal C),
 \quad U=\mathscr R,\quad F=\mathscr R\otimes W.
\]
The object $F$ is dualizable in $\mathcal E$ by
free scalar extension of the object duality.

\begin{lemma}[The two-port retraction]\label{lem:new-2-retraction}
There exist arrows $f:F\to U$, $g:U\to F$ and
transformations
\[
                          1_F\longrightarrow gf\longrightarrow1_F
\]
with composite $1_{1_F}$.
\end{lemma}

\begin{proof}
For the word $a=+-$, use the adjunction
$I_0\dashv R_0$ to define $\alpha:I_0e\to I_a$
corresponding to $1_e$ under $R_0I_a=e$. Use
$I_a\dashv R_a$ to define $\beta:I_a\to I_0e$
corresponding to $\eta:1_{W_a}\to ce=R_a I_0e$.
Under the first adjunction their composite is
\[
                 e\xrightarrow{e\eta}ece
                   \xrightarrow{\lambda e}e .
\]
Indeed the action $H_{a,0}H_{0,a}\to H_{0,0}$
closes the two matched middle ports, applying the
counit to the resulting circle. By
\eqref{eq:two-triangles}, $\beta\alpha=1_{I_0e}$.

Extend $I_+,I_-$ by $\mathscr R$-linearity to
$f_+:F\to U$ and $f_-:F^\vee\to U$.
Multiplication \eqref{eq:product} identifies the
extension of $I_a$ with $f_+\otimes_{\mathscr R}f_-$,
using $U\otimes_{\mathscr R}U=U$. Consequently
the two transformations exhibit evaluation
$\operatorname{ev}_F:F\otimes_{\mathscr R}F^\vee\to U$
as a retract of $f_+\otimes_{\mathscr R}f_-$.
Transpose in the object duality of $F$.
Evaluation becomes $1_F$, and the product becomes
$g f_+$ where
\[
 g:U\xrightarrow{\operatorname{coev}_F}
     F\otimes_{\mathscr R}F^\vee
                   \xrightarrow{1_F\otimes f_-}F.
\]
Transposition preserves the composite of the two
transformations. Take $f=f_+$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:new-rigid-atlas}]
The maps in the construction of $Y$ are $0$-proper covers
by Lemmas~\ref{lem:cyclotomic-chart},
\ref{lem:new-tate-periodization} and
Proposition~\ref{prop:new-relative-rigidity}. The cyclotomic
source is $0$-proper over $D$, so the composite $Y\to D$ is
$0$-proper. Composition also gives absolute $2$-affineness.

By \cite[Lemma 8.13]{Gestalten}, the retraction of
Lemma~\ref{lem:new-2-retraction} puts $F$ in the
$\mathcal V$-linear category generated by $U$ under
colimits. Tensor the retraction transformations to
obtain the same result for every free word in
$W,W^\vee$ (which are isomorphic). We now compare
the free words to the free chart generators in
\eqref{eq:atomic}.

Every generator $Z$ of the geometric presentation over
$B$ admits a locally closed immersion
$i:Z\hookrightarrow\AAff_B^d\hookrightarrow P^d$.
For example, the bounded charts of
\cite[Definition 9.49]{Aoki} are closed in $P^d$.
For $r\le1$ the cut $|t|\le r$ is closed in $D_0$.
For $r>1$ it contains $D_0$ and meets $D_\infty$
in $1/r\le |t^{-1}|\le1$. The defining equations are
closed in the product of these cuts.

For general $Z$ use extension by zero on the open part
of the immersion and closed pushforward on the closed
part \cite[Proposition 9.4 and Corollary 10.2]{Berkovich}.
The graph kernels are compact. On each product of discs
their restrictions are the pushforwards of the unit
of the inverse image chart along its graph into the
product with $Z$. These are maps in the chart formalism,
and Lemma~\ref{lem:projective-gluing} computes compactness
by the finite cover. The composite
\[
                  [Z]\xrightarrow{i_!}[P^d]\xrightarrow{i^*}[Z]
\]
is the identity. Indeed, by base change its kernel is
the pushforward of the unit along
$Z\times_{P^d}Z\to Z\times_B Z$. Since $i$ is a
monomorphism this map is $\Delta_Z$.
Free scalar extension at both stages of the
construction of $Y$ preserves this retraction.
Every free chart is therefore a retract of a word
already in the subcategory generated by $U$.
The free charts generate $\mathcal E$ by
\eqref{eq:atomic} and the two free module bars.
Hence $U$ generates $\mathcal E$.

The canonical map $Y\to\Gest_D(A_Y)$ to the $1$-affine
truncation induces the following adjunction at level two,
using $\OO(D)_2=\Mod_{D(\Z)}(\V)$ and transitivity of modules.
\[
 \Mod_{A_Y}(\mathcal V)
 \ \underset{[U,-]_{\mathcal V}}{\overset{U\otimes_{A_Y}-}
                                {\rightleftarrows}}\ \mathcal E,
 \qquad A_Y=\underline{\End}_{\mathcal E}(U)=\OO(Y)_1 .
\]
The left adjoint is the symmetric monoidal comparison
induced by the unit of $\mathcal E$. The right adjoint
forgets to $\mathcal C$ and then applies
$[\one,-]_{\mathcal V}$. It is cocontinuous and
$\mathcal V$-linear. On a free module $A_Y\otimes V$
the adjunction unit identifies it with
$[U,U\otimes V]_{\mathcal V}$, by linearity.
Taking free resolutions proves full faithfulness of
the left adjoint. Its colimit-closed linear image
contains $U$, hence is all of $\mathcal E$.
This proves that the canonical comparison is a symmetric
monoidal equivalence. Both Gestalten are $2$-affine over
$D$, so the fully faithful spectrum construction at that
level identifies them. Thus $Y$ is $1$-affine over $D$.

For the comparison nerve use the $1$-affine,
$0$-proper diagonal of $\mathfrak M$ in the
Cartesian square for $Y\times_{\mathfrak M}Y$
over $Y\times_DY$. Its base change gives absolute
$1$-affineness and $0$-properness. Impose this
diagonal condition on each consecutive pair in
a finite product of $Y$ over $D$. Base change and
composition give the same properties for every
$Y_n$. The augmentation realizes to $\mathfrak M$
by effective epimorphy. In particular for every $r\ge1$
we have
\[
 \OO(\MM)_r\simeq\lim_{[n]\in\Delta}\OO(Y_n)_r
\]
by levelwise computation of countable limits of Stefanich
rings \cite[Section 7.4]{Gestalten}.

The closed characteristic-$p$ locus is the pullback
of the zero section of the universal ring along $p$.
A closed immersion is $0$-proper and $0$-affine by
\cite[Proposition 8.7(ii) and Definition 8.9]{Gestalten}.
Its pullback and composition preserve both
properties just proved. Coefficient extension to
$\Gest(D(\F_\ell))$ is base change of the
coefficient base by
\cite[Propositions 6.6 and 6.13]{Gestalten}.
It preserves affine maps and properness.
The cover and its comparison diagram pull back along
both maps, in either order.
\end{proof}

\section{The coefficient category and common refinements}
\label{sec:coefficients}

For a chart $X$ over $B$ put
\[
 F_X=\RR\otimes[X],\qquad \mot_Y(X)=[U,F_X]_{\V},\qquad
 \mot_{\mathrm w}(X)=\prod_a\mot_{\TT}(X\times_B P^{|a|}).
\]
The object $[X]$ in this formula is the periodized image
of the chart. The category $\mot_Y(X)$ is a module over
$A_Y=\mot_Y(B)$. The same notation applies to products
with powers of $P$.

\begin{theorem}[Coefficients and exterior products]\label{prop:new-cover-coefficients}
For each matching $s$ let $p_{s,X}=1_X\times p_s$ and
$q_{s,X}=1_X\times q_s$. The formula
\[
   (H_{*,X}M)_b=\bigoplus_a\bigoplus_{s:a\to b}
                       (q_{s,X})_!p_{s,X}^*M_a
\]
defines a monad on $\mot_{\mathrm w}(X)$ with
stacking multiplication and the reduced trace on
closed components. There are natural equivalences
\begin{equation}\label{eq:coefficients}
  \mot_Y(X)\simeq\Alg_{H_{*,X}}(\mot_{\mathrm w}(X)).
\end{equation}
Exterior product induces an equivalence
\begin{equation}\label{eq:kunneth}
   \mot_Y(X)\otimes_{A_Y}\mot_Y(Z)
             \xrightarrow{\ \sim\ }\mot_Y(X\times_B Z).
\end{equation}
It sends free objects at $a,b$ to the free object at $ab$
on the exterior product of their coefficients. At $X=B$,
\eqref{eq:coefficients} presents $\OO(Y)_1$ as a rigid
symmetric monoidal category over $D(\Z)$ with unit the
free object at the empty word on $\one$.
\end{theorem}

\begin{proof}
The diagonal correspondences make every chart self-dual
by the same fibre product calculation as in \eqref{eq:dual},
using $!$ on the forward legs. Thus
\[
 [U,F_X]_{\V}\simeq [\one,\RR\otimes[X]]_{\V}
        \simeq [[X],\RR]_{\V}
        \simeq \LMod_H([[X],L]_{\V}).
\]
The first equivalence is free extension and the last is
\eqref{eq:incoming}. Taking the projections to the words
and applying \eqref{eq:periodized-kernels} identifies
$[[X],L]_{\V}$ with $\mot_{\mathrm w}(X)$.
Composition in \eqref{eq:kernels} leaves the $X$-coordinate
fixed and acts on the other coordinates by the indicated
correspondences. This proves \eqref{eq:coefficients}.

The symmetric monoidal equivalence in the proof of
Theorem~\ref{thm:new-rigid-atlas} has inverse $[U,-]_{\V}$
with its $A_Y$-action. Apply this inverse to
\[
          F_X\otimes_{\RR}F_Z\simeq F_{X\times_B Z}.
\]
Its structural map is exterior product, giving
\eqref{eq:kunneth}. In the description by arrows into $\RR$,
a free entry on $K:[X]\to W_a$ is $I_a K$.
The product with $I_b K'$ is
$m(I_a\otimes I_b)(K\otimes K')=I_{ab}(K\otimes K')$.
The two free resolutions determine this product on all
objects. The empty word supplies the unit. Finally,
$Y\to D$ and its diagonal are $0$-prim, giving the
right adjoints to the unit and multiplication of $A_Y$
in the required module categories by the forward
implication in the proof of \cite[Proposition 6.14]{Gestalten}.
\end{proof}

For example, the action maps for the pair of words
$+-\leftrightarrow0$ are
\[
      \pi_*\Delta^*M_{+-}\to M_0,\qquad
                          \Delta_*\pi^*M_0\to M_{+-}.
\]
By Lemma~\ref{lem:stacking} the composite
\[
    \pi_*\pi^*M_0\simeq\pi_*\Delta^*\Delta_*\pi^*M_0
        \longrightarrow\pi_*\Delta^*M_{+-}\longrightarrow M_0
\]
is the reduced trace. Under the periodized splitting
$\pi_*\pi^*M_0\simeq M_0\oplus M_0$ it is projection
to the second summand.

\subsection*{Independent colours}

With two independent systems of matchings the product
of the algebras can be computed by giving each strand
the label of its system. This also allows the individual
lines to be replaced by different spaces.

\begin{proposition}[Coloured refinements]\label{thm:new-colored-rigid-refinement}
Suppose $(P_i)_{i\in C}$ is a countable family of proper
static spaces including $P$ with its chosen adjunction.
Assume that all mixed powers
have the kernel calculus \eqref{eq:kernels} over $\TT$,
with compact strand kernels and proper base change, and
that each diagonal pair $e_i,c_i$ gives object duality
and an adjunction $e_i\dashv c_i$.
There is a common absolutely $1$-affine,
$0$-proper cover of $\mathfrak M$ on which the free
images of all the chart objects have the two-port
retractions of Lemma~\ref{lem:new-2-retraction}.

For colours in $J\subseteq C$ write $\mathscr R_J$
for their matching algebra. These are countably
presented and rigid and satisfy
\[
         \mathscr R_\varnothing=\one,\qquad
         \mathscr R_{J\sqcup K}\simeq
                      \mathscr R_J\otimes\mathscr R_K
                        \quad (J\cap K=\varnothing).
\]
Forgetting any subset of colours gives relatively
$1$-affine, $0$-proper covers. Projections compose
coherently and commute with changes of coefficients
preserving the stipulated kernel operations and
adjunctions.
\end{proposition}

\begin{proof}
Give each port a colour and pair only opposite
signs of the same colour. A component of the stacked
graph now has a coordinate in its own $P_i$, and a
closed component uses the corresponding counit.
The proof of Lemma~\ref{lem:stacking} applies to these
graphs with their colour labels. Words are still
countable and their objects are dualizable.
The weighted bar and its compactness proof are
unchanged. Transposition preserves the colour and
the representable bar contracts at the specified
coloured identity. This proves module-linearity
of the right adjoint as in
Lemma~\ref{lem:projection-bend}. The empty matching
gives a split unit, so every relative source is a
cover. For a fixed $i$ the cap and cup of that
colour give \eqref{eq:key-triangle} and hence
the retraction. The inclusion of the projective-line
colour generates as in Theorem~\ref{thm:new-rigid-atlas}.

For the product comparison, sort every word of
$J\sqcup K$ by placing the $J$-ports before the
$K$-ports and preserving their internal order.
The sorting is an invertible permutation matching.
A matching between sorted words is the pair of
its $J$-matching and $K$-matching. Its kernel
is their tensor product. The two monad actions
commute. The outgoing universal property
\eqref{eq:outgoing} on these sorted words is
therefore the two commuting actions represented
by $\mathscr R_J\otimes\mathscr R_K$.
Transport along the sorting permutations extends
this comparison to all words. Sorting the
concatenation is precisely interchange of the two
tensor blocks, so the equivalence preserves
multiplication. For several colours these
permutations are determined by the final order
of ports, giving coherence of the projections.
On the relative spectra forgetting colours is
base change of the cover for the complementary
colours. Every step uses kernel operations and
bar identities, which commute with coefficient
extension as asserted.
\end{proof}

\subsection*{The comparison nerve}

Let $\mathscr B=B_1(Y\to\MM)$ in $\OO(\MM)_2$.
Fix a finite set $J_0$ and a map $E\to\mathfrak M^{J_0}$
over $D$, with components $e_v$. Take powers over $D$ and put
\[
 B_E=\bigotimes_{v\in J_0}e_v^*\mathscr B .
\]
One factor of $B_E$ records one lift of $e_v$, shared
by every occurrence of $v$.

\begin{corollary}[Shared lifts]\label{cor:addressed-atlas}
For the comparison nerve
$E_n=E\times_{\mathfrak M^{J_0}}Y_n^{J_0}$ one has
\[
  \OO(E_n)_2\simeq\Mod_{B_E^{\otimes(n+1)}}(\OO(E)_2),
  \qquad
  \OO(E_n)_1\simeq[\one_E,B_E^{\otimes(n+1)}]_{\mathcal V}.
\]
The algebra maps corresponding to the comparison
nerve insert units and multiply adjacent factors.
\end{corollary}

\begin{proof}
The tower defining $Y$ has relative affine levels
$1,0,1$, so its composite is relatively $1$-affine. By
\cite[Propositions 6.2 and 6.6]{Gestalten}, relative
defining algebras pull back under base change
and take fibre products of relative affine
sources to tensor products of commutative
algebras. Thus $E_0$ is defined by $B_E$ and
$E_n$ by $B_E^{\otimes(n+1)}$. This gives the
level-two description and the insertion and
multiplication maps. Taking the enriched
endomorphisms of its free module on $\one_E$
gives the second formula.
\end{proof}

For $Y_n$ we can describe the algebra of coefficients
directly on the geometric base. Write
$S=\mathcal M_{\mathrm{arc}}(\Z)$ and put
\[
 B^{[n]}=B^{n+1}_S,\qquad
 \TT^{[n]}=\TT^{n+1}_{\MM},\qquad
 \LL^{[n]}=\bigotimes_{j=0}^n b_j^*\LL ,
\]
where $b_j:B^{[n]}\to B$ is projection. Let $P_n$ be the
projective line over $B^{[n]}$. For a tuple
$\mathbf a=(a_0,\ldots,a_n)$ of signed words write
$|\mathbf a|=\sum_j|a_j|$. Define
\[
 \mathcal F_n=
  \prod_{\mathbf a}
  \Mod_{\LL^{[n]}}\bigl(\mot(P_n^{|\mathbf a|})\bigr).
\]
The $n+1$ projections supply trivializations of the Tate
line on $\TT^{[n]}$. Let $H_j$ act by the
formula of Theorem~\ref{prop:new-cover-coefficients} on
the $j$th block of coordinates, with the other blocks fixed.
Use the $j$th trivialization in its circle contraction.

\begin{theorem}[Coefficients of the comparison nerve]
\label{thm:nerve-coefficients}
The monads $H_0,\ldots,H_n$ commute by interchange of
disjoint blocks. Write $\mathcal A^n$ for the category
of their coherent commuting actions on $\mathcal F_n$,
with tensor given on free entries by blockwise
concatenation and exterior product.
There are symmetric monoidal equivalences
\[
       \OO(Y_n)_1\simeq\mathcal A^n,\qquad
       \mot(S)\simeq\operatorname{Tot}(\mathcal A^\bullet).
\]
On free entries, cofaces insert an empty word and
codegeneracies concatenate adjacent words. The coefficients
pull back along the corresponding projection or diagonal
of the base spaces with extension of the Laurent scalars.
\end{theorem}

\begin{proof}
Transmutation takes $B^{[n]}$ to the corresponding fibre
power of $\TT_0$ by \cite[Proposition 9.5]{Gestalten}.
The $0$-affine base change formula gives
\[
    \TT^{[n]}\simeq
      \Gest_{[B^{[n]}]_{\mathrm{mot}}}(\LL^{[n]}).
\]
For $t_j:\TT^{[n]}\to\TT$ the projections, the $1$-affine
formula in turn gives
\[
     Y_n\simeq\Gest_{\TT^{[n]}}
            \Bigl(\bigotimes_{j=0}^n t_j^*\RR\Bigr).
\]
On free chart objects pullback is geometric base change
by \cite[Proposition 9.4 and its construction]{Gestalten}.
It carries the discs and circle to those of $P_n$,
preserves the weighted bar \eqref{eq:weighted-bar} and
transports the trace with its chosen trivialization.
Apply the product calculation of
Proposition~\ref{thm:new-colored-rigid-refinement} with
one colour for each projection. The sorted words are
exactly the tuples $\mathbf a$. On taking enriched Hom
from the unit, \eqref{eq:periodized-kernels} gives the
entries of $\mathcal F_n$ and \eqref{eq:incoming} in
each block gives the commuting actions.

Omitting a lift inserts the unit both in the Laurent
algebra and in the matching algebra. Repeating a lift
identifies two trivializations, multiplies their Laurent
factors, and applies $m$ to the two matching factors.
Formula \eqref{eq:product} gives precisely concatenation,
with juxtaposition on matchings. The bar resolutions
extend these formulas from free objects to the full
categories. Their cosimplicial identities are those of
unit and multiplication. Taking the limit now gives
$\OO(\MM)_1=\mot(S)$ by Theorem~\ref{thm:new-rigid-atlas}.
\end{proof}

For instance, on $\TT^{[1]}$ let $\tau_j:J\to\one$ be the
two trivializations and put $u_{01}=\tau_1\tau_0^{-1}$.
The map $c\to c_J$ uses $\tau_j^{-1}$, so the two circle
contractions satisfy $\lambda_1=u_{01}^{-1}\lambda_0$.
On the diagonal $u_{01}=1$, and on $\TT^{[2]}$ cancellation
of $\tau_1$ gives $u_{12}u_{01}=u_{02}$.

\end{document}